\documentclass[aps,prl,reprint,10pt,twocolumn,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{adjustbox}

\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors={blue!55!black},pdftitle={From Ordered Quantum Measurements to Generalized Hydrodynamics in a Bose Gas and a Spin Chain},pdfauthor={Jiaxu Wen}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\divop}{\operatorname{div}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Q}{\mathbb{Q}}

\begin{document}

\title{From Ordered Quantum Measurements to Generalized Hydrodynamics in a Bose Gas and a Spin Chain}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Version 1.1.0, 1 January 2027}

\begin{abstract}
Two interacting clouds can carry different rapidity distributions before they overlap. What fixes the physical current after they meet, and when do the transported densities also determine the microscopic local state? We derive a conditional current law from the first variation of a single ordered pair of density readings in both the repulsive Lieb--Liniger Bose gas and the spin-$1/2$ XXZ chain. Differentiating this pair before and after smoothing the spatial order cancels the reference flux and external weights, isolating the conditional determinant between occupied and available-state rows without invoking a hierarchy of higher ordered moments or assuming an eigenstate current formula. Lifting the density continuity laws to paths selects the initial occupation graph at every time, including across empty slots. A comparison of two copies at the same spatial center converts entropy saturation and uniqueness into spatial-mean convergence of microscopic interval states. In the gas, a linear relative entropy bound and a deterministic entrance select the weak trajectory without a common rapidity envelope. In the chain we obtain interval-state convergence for smooth finite-source Gibbs preparations on the easy axis and at fixed rational easy-plane angles, with field-zero conditions at isotropy. At irrational angles we identify the weak spin current for common-sign fields. In both models a two-period preparation can have the same weak trajectory but different currents at a prescribed time.
\end{abstract}

\maketitle

\section{Experiments, Order of Inference, and Scope}
\label{sec:intro}

In one-dimensional integrable quantum many-body systems, microscopic interactions induce ballistic rearrangements of quasiparticle velocities whose macroscopic description is generalized hydrodynamics (GHD). Starting from an inhomogeneous initial state, however, three genuinely distinct questions must be separated:
\begin{enumerate}
\item Which equation transports the distribution of conserved densities on the Euler scale?
\item Does its solution determine the reduced density matrix on a microscopic interval at almost all centers in spatial mean?
\item Can a local probe be fixed at a single preassigned position or at a specified clock \emph{before} taking the scaling limit?
\end{enumerate}
The first answer feeds into the second through entropy saturation, while the third depends delicately on how the sample was prepared and on which observable the probe measures.

Throughout, we work in units with $\hbar=1$ on periodic rings of circumference $R$ and study two canonical integrable Hamiltonians: the repulsive Lieb--Liniger Bose gas with particle mass $1/2$ and coupling $0<c<\infty$, and the spin-$1/2$ XXZ chain with lattice spacing one, $S^\alpha=\sigma^\alpha/2$, exchange $J\neq 0$, and anisotropy $0<|\Delta|<\infty$,
\begin{align}
H_{\mathrm{g}} &= -\sum_i \partial_i^2 + 2c\sum_{i<j}\delta(x_i-x_j),
\label{eq:Hg}\\
H_{\mathrm{s}} &= J\sum_x \bigl(S_x^x S_{x+1}^x + S_x^y S_{x+1}^y + \Delta S_x^z S_{x+1}^z\bigr).
\label{eq:Hs}
\end{align}
An initial state $\Gamma_0$ evolves unitarily as $\Gamma_\tau = \ee^{-\ii \ell\tau H}\Gamma_0 \ee^{\ii\ell\tau H}$ in Euler space-time coordinates $X=x/\ell$ and $\tau=t/\ell$. On the spin chain, negative anisotropy $\Delta<0$ reduces to the positive branch via an axial half-turn at alternate sites sending $(J,\Delta)\mapsto (-J,-\Delta)$, with both preparation and observables transformed back so that the physical parity of transverse words is preserved; on odd rings the altered bond is placed beyond all buffered observation cones.

We consider the joint Euler scaling limit $\ell\to\infty$ with $R/\ell\to\infty$, placing any periodic return wall or seam outside the buffered compact observation windows specified in each experiment. The same conclusions hold when the thermodynamic limit $R\to\infty$ at fixed $\ell$ is taken first, followed by $\ell\to\infty$, whenever the indicated fixed-scale readings exist, since each fixed-scale expectation can be approximated on sufficiently large rings along a joint sequence; finite-range Gibbs preparations possess this thermodynamic limit automatically. A spatial reading integrates against a fixed smooth compactly supported test $f\in C_c^\infty(\R)$ with the scaled measure $\dd\lambda_\ell$, meaning $\dd x/\ell$ in the gas and counting measure divided by $\ell$ on the chain. All currents are oriented rightward.

\begin{table*}[t]
\caption{\label{tab:comparison}The ordered-pair argument and its microscopic inputs. Lettered sections refer to the Supplemental Material~\cite{SM}.}
\begin{ruledtabular}
\begin{tabular}{p{2.74cm}p{4.3cm}p{4.5cm}p{4.55cm}}
Ingredient / regime & Common mechanism & Lieb--Liniger gas ($0<c<\infty$) & Spin-$1/2$ XXZ chain ($J\Delta\neq 0$) \\
\hline
Entrance data & Simultaneous weak densities; conditional propagation on random entrances & Linear relative entropy $D_R=O(\ell)$ to thermal $\sigma_R$; local count cutoffs; \emph{no} rapidity envelope needed (G2--G3) & Real carrier probes (plus terminal pair at rational $\gamma/\pi$ and strict spin); or finite fundamental Gibbs $K_0$~\eqref{eq:gibbs_K0} (S1) \\
Sharp ordered derivative & First variation of $V r$ against density cylinder $Q$ (D1, D5--D6) & Rapidity shift + scattering-phase compensator; contact cancels before smoothing; $(p,q)=(4,8/5)$ (D2) & Time-averaged exact prefix; lattice separation~\eqref{eq:lat_sep} + joint extreme components; $(p,q)=(2,2)$ (D3--D4) \\
Graph selection & $\divop[\chi_0(U)h(E)G]=-\chi_0(U)h'(E)D$; flat slots included (D7) & Barrier in $C_0(\R_k)$ via dyadic rapidity shells; lower slope $g\ge 1/(2\pi)$; area-to-height (G3, D7) & Characteristic cone $|w|\le v_* g$; signed magnetic boundary on ladders; split tie at rational $\gamma/\pi$ (D7, S2--S4) \\
Transport conclusions & $\divop R=\divop G=0$, $[G,R]=0$, $P=F(U)$ at every $\tau$, currents in spacetime & Uniform weak densities (incl.\ number, momentum, particle flux) on compact $\tau$; energy error in $L^1_\tau$; general fluxes/stress/contact in spacetime (G3--G4) & Uniform weak measured densities at every $\tau$; fixed-clock energy current; spin pair on $|\Delta|\ge 1$, rational $\gamma/\pi$, and common-sign irrational cones (S1, S10) \\
Spatial-mean local states & Two-copy same-center $A\otimes A$ + entropy saturation (Sec.~\ref{sec:local}) & Finite Neumann energy truncation + cross-block positivity $\Rightarrow$ energy-weighted trace (G4--G5); prescribed center for smooth drives via Ref.~\cite{WenCompanion2026} & Complete matrix basis $\Rightarrow$ trace norm~\eqref{eq:S2} for~\eqref{eq:gibbs_K0} on $|\Delta|>1$, rational $\gamma/\pi$, and XXX away from mixed zero cones (S7--S12) \\
Fixed-time tests & Two-period refocusing~\eqref{eq:focus_excess} (F1--F8) & The stress and, after a boost, the energy current distinguish two releases at the focal time. & The longitudinal spin current distinguishes the two easy-axis preparations. \\
\end{tabular}
\end{ruledtabular}
\end{table*}

Reference~\cite{WenScalar2026} (Theorem~1) derived microscopic density readings for the repulsive Lieb--Liniger gas after release from a scalar local potential. Ref.~\cite{WenInitial2026} analyzed the same Bose gas in four theorems (with Supplemental Material Secs.~T1--T8 on transport, I1--I7 on interval states, F1--F7 on focusing, L1--L10 on compact filling, and N on numerical illustration): Theorem~1 proved fixed-time currents and spatial means of energy-weighted interval distances for two classes of smooth drives including $o(\ell)$ relative perturbations; Theorem~2 obtained prescribed-center ordinary trace convergence and the physical uncut energy flux only for exact inverse drives with compact excess filling; Theorem~3 derived weak transport under a \emph{common rapidity envelope} over space; and Theorem~4 exhibited fixed-time refocusing. In addition, the separate companion Ref.~\cite{WenCompanion2026} (Supplemental Material, Secs.~L1--L10, R1--R11, and IN1--IN9) supplies fixed-drive prescribed-center energy-weighted interval estimates, point-contact convergence, fixed-clock uncut energy current convergence, and registration tests.

The common step is the conditional current identity in Sec.~\ref{sec:common}. The same argument propagates the initial occupation graph across flat slots. Section~\ref{sec:local} treats interval states and gives a sufficient spatial error scale for an individual center. Sections~\ref{sec:gas} and~\ref{sec:chain} select the physical solutions. Section~\ref{sec:focus} constructs a fixed-time test that distinguishes two preparations even when their weak density trajectories agree.

\section{Unified Closure of the Current Law from One Ordered Pair}
\label{sec:common}

\subsection{Measured rows, covariance obstruction, and Transport Theorem}
\label{sec:common_thm}

At a fixed species and rapidity label, let $R=(r,j)$ denote the occupied density and its absolute rightward current, and let $G=(g,w)$ denote the density and absolute rightward current of available states (particles plus holes). Define the space-time divergence and the $2\times 2$ determinant (minor)
\begin{equation}
\divop R = \partial_\tau r + \partial_X j,
\qquad
[G,R] = gj - wr.
\label{eq:div_minor}
\end{equation}
Both rows are reconstructed linearly from physical microscopic readings. In a direct scattering representation,
\begin{equation}
G = (a_0, b_0) + L R,
\label{eq:direct_rep}
\end{equation}
where $(a_0,b_0)$ is the bare density-current pair and the scattering operator $L$ acts on spectral labels with the \emph{same} kernel on both columns. In the repulsive Bose gas, $a_0 = 1/(2\pi)$, $b_0 = k/\pi$, and $L=\mathcal{T}$ is rapidity convolution with $P_c(k)=c/[\pi(c^2+k^2)]$. On the spin chain, we also use affine reconstructions of $(R,G)$ from auxiliary real carrier measurements without eliminating those carriers first.

Form anchored spatial primitives $P$ and $U$ with constants fixed at the space-time origin $(X,\tau)=(0,0)$,
\begin{equation}
(P_X, P_\tau) = (r, -j), \qquad (U_X, U_\tau) = (g, -w).
\label{eq:primitives}
\end{equation}
Anchoring at $(0,0)$ integrates no infinite reservoir at the far left; adding an arbitrary time-dependent constant to either potential would alter a physical flux. For a concentrating entrance, the initial profiles $P^0(X)=\int_0^X r^0$ and $U^0(X)=\int_0^X g^0$ determine a nondecreasing $1$-Lipschitz function $F$ with $F(0)=0$ via $P^0=F(U^0)$. For a random entrance, this assignment is made realization by realization on the joint initial density law.

\begin{theorem}[Ordered-pair transport theorem]
\label{thm:transport}
Assume either of the following entrance conditions:
\begin{enumerate}
\item[(i)] Repulsive Bose gas~\eqref{eq:Hg} ($0<c<\infty$): states of relative entropy $D(\Gamma_0\Vert\sigma_R)=O(\ell)$ to the positive-temperature thermal reference $\sigma_R$ of Sec.~\ref{sec:gas_barrier}, observed through simultaneous weak marked densities with local count cutoffs. No common rapidity envelope over space is assumed.
\item[(ii)] Spin-$1/2$ XXZ chain~\eqref{eq:Hs} ($J\Delta\neq 0$): simultaneous weak densities of the real carrier probes of Sec.~\ref{sec:chain_carriers}, including the two interior terminal probes at rational easy-plane angles, together with strict spin densities for magnetic assertions. The ordinary species comprise the full ladder on the easy axis and at isotropy, and the measured record list in the easy plane.
\end{enumerate}
Take any limiting entrance law of these densities. On almost every path of the lifted simultaneous density law, the physical conditional currents satisfy, in space-time distributions,
\begin{equation}
\divop R = \divop G = 0, \qquad [G,R] = 0.
\label{eq:Da}
\end{equation}
Moreover, the initial graph $F$ propagates to all times as an identity of local spatial traces,
\begin{equation}
P = F(U), \qquad (r,j) = F'(U)(g,w),
\label{eq:graph_law}
\end{equation}
with the second identity holding almost everywhere on occupied or available slots and with zero occupied current on empty slots. In the direct representation~\eqref{eq:direct_rep}, the remaining closed equation is
\begin{equation}
U = a_0 X - b_0\tau + L F(U).
\label{eq:Db}
\end{equation}
In the record representation, $P_i=F_i(U_i)$ is substituted into the measured affine relations instead.
\end{theorem}

The order of operations in~\eqref{eq:Db} is essential: different incident populations are evaluated at \emph{their own} transported coordinates $U$ before performing the interaction sum $L$. In the uniqueness classes established in Secs.~\ref{sec:gas} and~\ref{sec:chain}, a concentrating entrance produces a deterministic trajectory, while a general entrance law is propagated branch by branch.

Why does~\eqref{eq:Da} require an ordered two-point measurement rather than single-point conservation laws alone? Consider a conditional mixture of two stationary components with weights $p$ and $1-p$, writing bars for conditional means and $\Delta$ for component differences. Even if each component obeys $[G_\alpha,R_\alpha]=0$, bilinearity gives
\begin{equation}
\begin{aligned}
\overline{[G,R]} - [\bar G, \bar R]&= \Cov(g,j) - \Cov(w,r)\\
&= p(1-p)[\Delta G, \Delta R].
\end{aligned}
\label{eq:cov_gap}
\end{equation}
For $R_\alpha=\theta_\alpha G_\alpha$, the discrepancy is $p(1-p)(\theta_1-\theta_2)[G_1,G_2]$; in direct variables it equals $p(1-p)[(L\Delta r)\Delta j - (L\Delta j)\Delta r]$. Distinct fillings and distinct slot velocities generate a nonzero covariance difference [Fig.~\ref{fig:order}], so conservation of each density alone leaves the macroscopic determinant $[\bar G,\bar R]$ undetermined.

To close this covariance gap, fix a smooth step $\chi\in C^\infty(\R)$ equal to $1$ far left and $0$ far right, centered so that $\int(\one_{Z<0}-\chi(Z))\,\dd Z=0$, and define the anchored spatial prefix and reference flux
\begin{equation}
\begin{aligned}
V(X) &= \int \bigl(\one_{Z<X}-\chi(Z)\bigr) g(Z)\,\dd Z,\\
C &= \int \chi'(Z) w(Z)\,\dd Z.
\end{aligned}
\label{eq:VC_def}
\end{equation}
On any bounded spatial chart, the integrand of $V$ has compact support. In direct variables, since $\int\chi'=-1$, one has $V = a_0 X + \int(\one_{Z<X}-\chi(Z))(Lr)(Z)\,\dd Z$ and $C = -b_0 + \int \chi' Lj$. The proof compares two evaluations of the time derivative of the ordered density $O_f=\int f V r$ weighted by an arbitrary density cylinder $Q$: a microscopic \emph{sharp-order} derivative, and a \emph{smoothed-order} derivative carried out on lifted ordinary paths using the same conditional one-current functional.

The order of limits is integral to this comparison (Supplemental Material~\cite{SM}, Sec.~D1). We fix the probes, local count plateaus $M$ in the gas, spectral smoothing on the chain, and a positive Euler rounding width $\delta>0$ before taking the scaling limit $\ell,R/\ell\to\infty$. On the chain we also keep microscopic spatial and temporal averaging lengths $n$ and $t_0\ge 1$ fixed during the scaling limit, then send $n\to\infty$ before $t_0\to\infty$, and remove Euler rounding $\delta\to 0$ before shrinking the spectral smoothing to the diagonal. In the gas, open-column bounds allow removing $\delta\to 0$ and range tails on each plateau $M$, then exhausting $M\to\infty$ inside the conditional identity.

\begin{figure*}[t]
\centering\includegraphics[width=.96\textwidth]{order.pdf}
\caption{\label{fig:order}Why the order of the readings matters. (a) The sharp and rounded spatial orders differ on a strip of width $2\delta$ (shaded); the derivative of its contribution compares a contact term with a product of macroscopic fields. The rounding shown is the integral of $(1+\cos\pi x)/2$ on $[-1,1]$. (b) The difference in Eq.~\eqref{eq:cov_gap} for two illustrative components $G_1=(1,0)$, $G_2=(1,1)$ with $R_i=\theta_i G_i$ and $(\theta_1,\theta_2)=(3/4,1/4)$. Each component has zero determinant. A free mixture (solid) need not satisfy the conditional identity (dashed).}
\end{figure*}
\subsection{Microscopic sharp-boundary derivatives}
\label{sec:sharp}

\emph{Repulsive Bose gas} (Supplemental Material~\cite{SM}, Sec.~D2).---Because the relative entropy budget $D(\Gamma_0\Vert\sigma_R)=O(\ell)$ is conserved under unitary evolution, Neumann cuts and thermal surface bounds uniformly control local energy and summed unit-interval count squares by $C(1+|J'|+D_R)$ at all times. To differentiate the sharp ordered product $Vr$ microscopically, we displace one rapidity coordinate and compensate the resulting two-body scattering phase using the smooth step $\chi$. Crucially, the contact discontinuity cancels \emph{before} the spatial order $\one_{X_i>X_l}$ of particle pairs is smoothed. The first variation yields the anchored ordered density $Vr$, its spatial current $Vj$, and the source $-Cr$, controlled by a kinetic action bound. Iterating the exclusion inequality produces a square-root bound in the local particle count, which implies local space-time integrability on bounded rapidity windows with exponents $(p,q)=(4,8/5)$ satisfying $1/p+1/q=7/8\le 1$, sufficient to multiply the limiting columns.

The comparison between sharp and smoothed orders is visible directly at the microscopic level. Let $\kappa_\delta$ be a smooth even probability kernel supported in $[-\delta,\delta]$ with left primitive $H_\delta(u)=\int_{-\infty}^u \kappa_\delta(s)\,\dd s$. Replacing $\chi(X_l)$ in the phase compensator by $H_\delta(X_i-X_l)$ (with bare shift phase $\ee^{-\ii z_* X_i}$) inserts precisely
\begin{equation}
\frac{1}{\ell}\sum_{l\neq i} P_c(k_i-k_l)
\bigl(\one_{X_i>X_l} - H_\delta(X_i-X_l)\bigr).
\label{eq:gas_strip_op}
\end{equation}
The energy shift and removed bare displacement contribute $b_0 r - a_0 j$, while the derivatives landing on the two legs of the smooth compensator contribute $-j(\kappa_\delta *_X \mathcal{T}r) + r(\kappa_\delta *_X \mathcal{T}j)$. Together they equal $-D_\delta$ of Eq.~\eqref{eq:Dt} below, with only one open marked current per term. At fixed $\delta$ and plateau $M$, extra Laplacian commutators cost $O_{M,\delta}(1/\ell)$, while the undifferentiated strip~\eqref{eq:gas_strip_op} costs $O_M(\sqrt{\delta})$ in the open-column pairing. Unlike the wave-packet construction of Doyon and H\"ubner~\cite{DoyonHubner2023} [Eqs.~(126)--(134)], only first-order shift estimates enter here, with no hierarchy of higher powers of the ordered coordinate; and unlike potential selection from a postulated closed equation~\cite{HubnerDoyon2024} (Sec.~2.1 and Theorems~8--10), the mixed current is derived before solving any potential equation.

\emph{Spin-$1/2$ XXZ chain} (Supplemental Material~\cite{SM}, Secs.~D3--D4).---Let $Q_{(p,x]}$ be a real interval charge constructed from an auxiliary transfer line (Sec.~\ref{sec:chain_carriers}) with common left cut $p$ beyond the tested window, and let $T_x J_{t_0}$ be the time-averaged cut-calibrated right current over a fixed microscopic duration $t_0\ge 1$. Writing $\mathcal{D}=\ell^{-1}\partial_\tau$ for the microscopic Heisenberg derivative $\ii[H_{\mathrm{s}},\cdot]$ and $\alpha_s$ for microscopic time evolution, define
\begin{equation}
\begin{aligned}
A_x^0 &= \frac{1}{t_0}\int_0^{t_0}\alpha_s Q_{(p,x]}\,\dd s,\\
d_x &= A_x^0 - A_{x-1}^0,\qquad k_x = T_p J_{t_0} - \mathcal{D} A_x^0.
\end{aligned}
\label{eq:chain_exact_pair}
\end{equation}
Then the microscopic continuity equation $\mathcal{D} d_x = k_{x-1} - k_x$ holds \emph{exactly}, and $k_x = T_x J_{t_0} + O(1/t_0)$ in operator norm. Both $d_x$ and $k_x$ are uniformly bounded. Averaging $d_x$ over $n$ sites differs from the interval charge per site by $O((1+t_0)/n)$ upon subtracting the two prefixes first, and replacing $d_x$ by the norm-limit local density on smooth spatial tests costs $O_f(n/\ell + (1+t_0+\log(1+n))/n)$. Because the derivative is always taken on the exact pair~\eqref{eq:chain_exact_pair}, summation by parts bounds Euler derivatives of tested densities independently of $t_0$.

At fixed spectral resolution, form finite real linear combinations $(d_x,k_x)$ for the occupied row and $(e_x,l_x)$ for the slot row (including constants as exact rows). With symmetrized product $A\circ B=(AB+BA)/2$, $\chi_y=\chi(y/\ell)$, and
\begin{equation}
V_x = \frac{1}{\ell}\sum_y (\one_{y<x}-\chi_y)e_y,
\qquad
C_\ell = \sum_y (\chi_{y+1}-\chi_y)l_y,
\label{eq:chain_VC}
\end{equation}
exact telescoping gives $\ell(V_{x+1}-V_x)=e_x$ and $\ell\mathcal{D}V_x = -l_{x-1}-C_\ell$. The lattice product rule therefore yields the exact microscopic identity
\begin{equation}
\begin{aligned}
&\ell\mathcal{D}(V_x\circ d_x) + \ell(V_{x+1}\circ k_x - V_x\circ k_{x-1}) \\
&\qquad = e_x\circ k_x - l_{x-1}\circ d_x - C_\ell\circ d_x.
\end{aligned}
\label{eq:Dp}
\end{equation}
To evaluate the microscopic contact term on the right-hand side against a smooth space-time test and a polynomial $Q$ of simultaneous exact density readings, introduce the separated minor
\begin{equation}
M_h(x) = k_{x+h}\circ e_x - d_{x+h+1}\circ l_x.
\end{equation}
Shifting the second contact product in~\eqref{eq:Dp} by one site costs $O(\ell^{-1})$ under the smooth test, yielding $M_0(x)$. Exact differentiation gives the lattice separation identity (extending the stationary eigenstate separation identity of Pozsgay, Jiang, and Tak\'acs~\cite{PozsgayJiangTakacs2020}, Eqs.~(3.8)--(3.15), to evolving states):
\begin{equation}
\begin{aligned}
\mathcal{D}(d_{x+h}\circ e_x)
&= M_{h-1}(x) - M_h(x) \\
&\quad + d_{x+h}\circ l_{x-1} - d_{x+h+1}\circ l_x.
\end{aligned}
\label{eq:lat_sep}
\end{equation}
The last difference telescopes in the base point $x$, while $\mathcal{D}=\ell^{-1}\partial_\tau$ integrates by parts onto the smooth time test and the density polynomial $Q$, whose time derivatives are $O(1)$. Hence shifting the separation $h$ by $1$ or translating $x$ by $1$ costs $O(\ell^{-1})$.

We average the two positions independently over $n$ sites (cost $O(n/\ell)$), discard the residual one-site offset (cost $O(1/n)$), and replace densities by interval averages and currents by translates of $J_{t_0}$ (cost $O((1+t_0)/n + 1/t_0)$). At fixed $n,t_0$, the contact insertion is a single quasi-local operator. Two structural properties of the scaling limit now evaluate it (Supplemental Material~\cite{SM}, Sec.~D4 and supporting chain chapters):
\begin{enumerate}
\item \emph{Conditional space-time invariance}: Equal-time normalized density tests commute asymptotically with one another and with a single translated quasi-local insertion, yielding via positivity a density law $\mu_\tau(\dd z)$ and a conditional state $\omega_{X,\tau,z}$ whose density means equal $z$ and whose current means define the one-current functional. Translating a site or shifting microscopic time by $s$ alters the smooth tests and exact polynomial by $O_s(1/\ell)$, so $\omega_{X,\tau,z}$ is invariant under lattice translations and physical time evolution.
\item \emph{Joint space-time extreme decomposition}: Spatial averages of quasi-local operators converge strongly to central operators $\bar A$ in the representation of $\omega_{X,\tau,z}$, and spatial density averages are time-invariant since their interval means change by $O((1+|s|+\log n)/n)$ over time $s$. Passing to a subsequent time average $\widehat A$ gives $\omega(\bar q\bar A)=\omega(\widehat q\widehat A)=\int \nu(q)\nu(A)\,\dd\pi_\omega(\nu)$, decomposing $\omega$ into joint space-time extreme components $\nu$.
\end{enumerate}
Sending $\ell,R/\ell\to\infty$ first, then $n\to\infty$, then $t_0\to\infty$ turns the contact term at fixed spectral smoothing into the \emph{component average} of the smoothed minors, conditioned by the same polynomial $Q$ as the one-current functional. On every joint extreme component $\nu$, the same reducing projection weights both faces of a double, enforcing $R_i(\nu)=\theta_i(\nu)G_i(\nu)$ for a branch probability $\theta_i(\nu)$ (Supplemental Material~\cite{SM}, Secs.~D3 and~S2). Smoothing the two rows separately at the same rapidity (by Fej\'er means on the circle or a rescaled nonnegative Schwartz probability kernel with compact Fourier support on the line) and passing to the spectral diagonal \emph{inside} the component average using uniform local $L^1$ rapidity bounds annihilates the contact term. (By contrast, a minor of two smeared rows need not vanish at finite resolution, and inverse operators act only at fixed cutoff.)

For the remaining prefix terms of~\eqref{eq:Dp}, rounding the step on Euler width $\delta\ell$ costs $O(\delta+\ell^{-1})$ at fixed probes; the rounded kernel is approximated by finite sums of smooth tensor tests involving only ordinary densities and at most one current. Removing $\delta\to 0$ before the spectral diagonal yields the same source $-Cr$ as in the gas. Explicitly, replacing the prefix by $\ell^{-1}\sum_y h(x-y)e_y$, where $\Delta h(m)=h(m+1)-h(m)$ is the unit mass at zero minus the normalized rounding mass of width $\delta\ell$, gives the signed crossing
\begin{equation}
\frac{1}{\ell}\sum_{x,y} f_x\Bigl[\Delta h(x-y)k_x\circ e_y
 - \Delta h(x-y-1)d_x\circ l_y\Bigr],
\label{eq:chain_crossing}
\end{equation}
whose inner mass reproduces the contact term of~\eqref{eq:Dp} and whose outer mass yields the smoothed strip minor with the exact one-site lattice offset. Local integrability holds with $(p,q)=(2,2)$ by boundedness.

\subsection{Two derivative rules, path lift, and strip subtraction}
\label{sec:strip}

Both models now give the same two derivative identities (Supplemental Material~\cite{SM}, Secs.~D5--D6). Let $z=(z_i)$ be a countable determining family of simultaneous ordinary density coordinates (including real carrier readings before inversion), with drifts $\dot z_i=\int (\partial_X f_i)j_i$ expressed through the conditional one-current functional. On smooth density cylinders $Q(z)$ define the drift operator $\mathcal{B}Q=\sum_i (\partial_i Q)\dot z_i$; in the gas include smooth local count cutoffs $\xi_M$ and their derivatives on an enclosing chart. With $O_f=\int f V r$ and $\E_\tau$ denoting expectation under $\mu_\tau$, the sharp microscopic calculations give, in time distributions,
\begin{align}
\partial_\tau \E_\tau Q &= \E_\tau \mathcal{B}Q,
\label{eq:Dr1}\\
\partial_\tau \E_\tau(Q O_f) &= \E_\tau\!\left[(\mathcal{B}Q)O_f
 + Q\int\bigl((\partial_X f)Vj - fCr\bigr)\right].
\label{eq:Dr2}
\end{align}
The \emph{same} conditioned single-current functional enters~\eqref{eq:Dr1} and~\eqref{eq:Dr2}; no joint law of two currents ever appears.

We invoke the superposition principle of Ambrosio and Trevisan~\cite{AmbrosioTrevisan2014} [Theorem~7.1 and Eqs.~(7.2)--(7.3)] \emph{solely} for the first equation~\eqref{eq:Dr1}. Using bounded cutoff coordinates at every integer threshold in the gas (where switching to a common larger plateau $M$ adds a cutoff-derivative error $O(1/M)$ times the integrable buffered current) and exact bounded probes on the chain, the equicontinuity and drift-integrability hypotheses of~\cite{AmbrosioTrevisan2014} are met using only equal-time quantum products. Superposition lifts $\mu_\tau$ to a probability law on paths that are absolutely continuous in every scalar coordinate with the stated drifts. In the gas, truncating a local chart count $N_\zeta=\int \zeta n$ below $M$ (vanishing above $2M$) produces path derivatives dominated by $C_2\int |\zeta'|\sqrt{n\mathcal{A}}\,\dd X$, which is integrable along almost every path (with $\mathcal{A}$ the local kinetic-action density). Dominated convergence in the integrated equation from $\tau=0$ gives a continuous representative of $N_\zeta$, so a sufficiently large plateau $M$ is inactive along almost every path. Exhausting charts yields $\divop R=\divop G=0$ almost everywhere on paths.

On these ordinary paths,~\eqref{eq:VC_def} and continuity imply $V_X=g$ and $V_\tau=-w-C$, so the anchored potential
\begin{equation}
U(X,\tau) = V(X,\tau) - V^0(0) + \int_0^\tau C(s)\,\dd s
\label{eq:U_from_V}
\end{equation}
satisfies $U_X=g$ and $U_\tau=-w$ (and analogously for $P$). Replacing $\one_{Z<X}$ by $H_\delta(X-Z)$ in~\eqref{eq:VC_def} defines $V_\delta$, which obeys $(V_\delta)_X = \kappa_\delta *_X g$ and $(V_\delta)_\tau = -\kappa_\delta *_X w - C$, and hence
\begin{equation}
\begin{aligned}
\divop(V_\delta R) &= -Cr + D_\delta, \\
D_\delta &= j(\kappa_\delta *_X g) - r(\kappa_\delta *_X w).
\end{aligned}
\label{eq:Dt}
\end{equation}
Under the local integrability bounds
\begin{equation}
r,g \in L^p, \quad j,w \in L^q, \quad 1<p,q<\infty, \quad \frac{1}{p}+\frac{1}{q}\le 1
\label{eq:Du}
\end{equation}
in space-time, bounded label windows, and the joint law---verified with $(4,8/5)$ in the gas and $(2,2)$ on the chain---spatial mollification converges strongly on interior windows, so $D_\delta\to D=gj-wr$ locally in $L^1$. Passing to the limit in distributions gives the pathwise identity
\begin{equation}
\divop(VR) = -Cr + D.
\label{eq:Dv}
\end{equation}
Note that differentiating the strip in distributions requires the strip errors of Sec.~\ref{sec:sharp} to vanish in time mean; smallness at a single instant would not suffice.

Because $O_f$ is absolutely continuous along paths by~\eqref{eq:Dv}, we differentiate $\xi_M Q O_f$ along paths ($\xi_M\equiv 1$ on the chain), integrate over the path law using~\eqref{eq:Du}, and subtract~\eqref{eq:Dr2} with the same weight $\xi_M Q$. The terms containing $\mathcal{B}(\xi_M Q)$, the spatial test derivative $\partial_X f$, and the reference flux $C$ cancel identically. For every smooth compact time test $\psi$, this leaves
\begin{equation}
\begin{aligned}
&\int \dd\tau\,\psi(\tau)\int \dd\mu_\tau(z)\,\xi_M(z) Q(z)\\
&\quad\times\int f(X,k) D(X,k,\tau,z)\,\dd X\,\dd k = 0,
\end{aligned}
\label{eq:Dw}
\end{equation}
where $k$ also stands for any fixed species and rapidity. Because the flux in $D$ is the conditional first moment determined by $(\tau,z)$ alone (without hidden path dependence), varying cylinder tests $Q$ (which separate finite signed measures on the countable coordinate space), time tests $\psi$, count plateaus $M$, and a countable determining family of $f$ yields $D=[G,R]=0$ almost everywhere in the joint law and on almost every path, proving~\eqref{eq:Da}.

This explains the exact role of the weight $Q$: omitting $Q$ would only show that the unconditional mean of $D$ vanishes, leaving the conditional current undetermined and unable to resolve~\eqref{eq:cov_gap}. On the chain, the inner limit was $\int [G(\nu),R(\nu)]\,\dd\pi_\omega$ while the outer limit is $[G(\omega),R(\omega)]$; Eq.~\eqref{eq:Dw} equates them conditionally.

\subsection{Common graph selection across flat slots and magnetic boundary}
\label{sec:graph}

To lift~\eqref{eq:Da} to the global graph identity~\eqref{eq:graph_law} even when slots vanish ($g=0$), we establish a quantitative comparison holding for any two identified classical rows with possibly nonzero $D=gj-wr$ (Supplemental Material~\cite{SM}, Sec.~D7). First, strong local $L^1_X$ traces of $P$ and $U$ at $\tau=0$ follow by pairing the subtracted step with compact smooth tests (discarding the rapidity tail of $\mathcal{T}$ in the gas via the bounded count and kernel decay, and using fixed inverse tests on the chain). Extending $P,U$ constantly to $\tau<0$ with densities $r^0,g^0$ and zero currents preserves both continuity equations with no jump at $\tau=0$; negative physical times follow by time reversal.

From $0\le r\le g$, increment comparison at $\tau=0$ yields a nondecreasing $1$-Lipschitz function $F$ on the initial slot range with $F(U^0)=P^0$ and $F(0)=0$ (constant on any interval where $U^0$ is constant; extend constantly beyond finite endpoints). Set $E=P-F(U)$. For any nonnegative smooth compactly supported slot test $\chi_0$ and bounded smooth $h$ with $h(0)=0$ and $|h'|\le 1$, smoothing $F$ and mollifying $(P,U)$ in~\eqref{eq:Du} yields across the initial face
\begin{equation}
\divop\bigl[\chi_0(U)h(E)G\bigr] = -\chi_0(U)h'(E)D.
\label{eq:graph_div}
\end{equation}
Indeed, all $U$-derivatives cancel by $g U_\tau + w U_X = 0$, leaving $g P_\tau + w P_X = -gj + wr = -D$, and smooth approximation of $F$ enters only in undifferentiated arguments; no separate trace of $Vr$ is needed.

Preimages of compact subintervals of the open slot range are uniformly spatially bounded on compact time slabs: in the gas because $g\ge 1/(2\pi)$ while local spatial averages of $U$ remain bounded, and on the chain because $|w|\le v_* g$ implies the characteristic cone enclosure
\begin{equation}
U^0(X - v_*|\tau|) \le U(X,\tau) \le U^0(X + v_*|\tau|).
\label{eq:U_cone}
\end{equation}
Integrating~\eqref{eq:graph_div} against a spatial cutoff equal to $1$ on this preimage, approximating $|E|$ by smooth truncations with $|h'|\le 1$, and exhausting the open slot range (whose finite endpoints carry zero slot mass) yields, for almost every $t\ge 0$,
\begin{equation}
\int g(t,X)|E(t,X)|\,\dd X \le \int_0^t\!\int |D(\tau,X)|\,\dd X\,\dd\tau
\label{eq:area_ineq}
\end{equation}
(adding $\int g^0|P^0-F(U^0)|\,\dd X$ on the right if an initial mismatch is present).

At each regular time slice, $P$ factors through $U$ by $0\le r\le g$, and $g\,\dd X$ pushes forward to Lebesgue measure on the slot range. Thus~\eqref{eq:area_ineq} bounds the \emph{area} between two continuous $1$-Lipschitz graphs. When $D=0$, the graphs coincide on the open slot range and by continuity at its finite endpoints---including every flat plateau where $g=0$ (for a singleton range on the chain,~\eqref{eq:U_cone} forces $g=r=w=j=0$). Local $L^1_X$ continuity extends $P=F(U)$ to \emph{every} time. Differentiating where $g>0$ (discarding the null set where $F'$ fails to exist) and using the current bounds $|w|,|j|\le v_*g$ on the chain where $g=0$ gives $(r,j)=F'(U)(g,w)$ almost everywhere, with zero occupied current on hole-only slots. For signed subordinate rows ($|r|\le g$, $|j|\le v_* g$, $D=0$), the same proof holds componentwise using a $1$-Lipschitz $F$ without monotonicity.

\emph{Sharp area-to-height bound.}---In slot coordinates, the difference of two graphs with slopes in $[0,1]$ is $1$-Lipschitz, so a supremal height $b_0=\|E\|_\infty$ on the full slot line subtends two right triangles of combined area at least $b_0^2$, giving $\|E\|_\infty \le (\int_0^T\int|D|)^{1/2}$ on $[0,T]$ with exact entrance (and area lower bound $b_0\min(b_0,W)/4$ on a finite range of width $W$). This square-root exponent is sharp (Supplemental Material~\cite{SM}, Sec.~D7): taking $U=X$ and $P = X/2 + \frac{\epsilon}{2}a_0(t)(1-|X/\epsilon|)_+$ with $a_0$ increasing smoothly from $0$ to $1$ obeys $0\le P_X\le 1$, reaches height $\epsilon/2$, and has $\int|D|=\epsilon^2/2$. Stability estimates for the identified rows follow in Sec.~D8 of~\cite{SM}; deriving convergence rates for a finite quantum sample would require bounds on its absolute microscopic residuals.

\emph{Magnetic boundary closure.}---On the easy axis ($|\Delta|>1$) and at isotropy ($|\Delta|=1$), set
\begin{equation}
(m, c_{\mathrm{sp}}) = (1/2,0) - \sum_{s\ge 1} s\int R_s(u)\,\dd u
\end{equation}
and let $(M, J^{\mathrm{sp}})$ be the physical spin row (longitudinal spin, or the full isotropic vector with current $J(\mathbf{S}_x\times\mathbf{S}_{x+1})$). On each joint extreme component, $m=|M|$, and joining the state in both orders to a polarized vacuum of unit direction $e$ yields $|c_{\mathrm{sp}} - e\cdot J^{\mathrm{sp}}| \le v_{\mathrm{LR}}(|M|-e\cdot M)$ (Supplemental Material~\cite{SM}, Sec.~D7 and supporting chain chapters). For $M=0$ both currents vanish; otherwise choosing $e=\pm M/|M|$ (and tilting $e$ slightly at isotropy, where the right-hand side changes only quadratically, forcing zero transverse current) annihilates the inner minor against the unsigned slot $(m,c_{\mathrm{sp}})$. On selected rows, testing continuity with a smoothed cone indicator gives the backward cone bound
\begin{equation}
\int_I\!\int_B r_s(X,\tau,u)\,\dd u\,\dd X
\le \int_{I^{v_*|\tau|}}\!\int_B r_s^0(X,u)\,\dd u\,\dd X,
\label{eq:back_cone}
\end{equation}
where $I^h$ is the $h$-enlargement of $I$. Weighting by $s$ and summing controls length and rapidity tails by the entrance tails, justifying continuity and traces of $(m,c_{\mathrm{sp}})$ and yielding $m J^{\mathrm{sp}} = M c_{\mathrm{sp}}$ on conditional paths. Applying~\eqref{eq:graph_law} with $G=(m,c_{\mathrm{sp}})$ transports the initial sign, direction, or contracted ratio $M^0/m^0$ in unsigned mass coordinates, with zero spin current where $m=0$. At a rational easy-plane angle,~\eqref{eq:graph_law} applies twice on the single terminal slot $U_*$ (Sec.~\ref{sec:chain_carriers}). At an irrational easy-plane angle, the same ordered subtraction retains a possibly nonzero inner minor, leaving the relative spin current undetermined for opposite signs (Sec.~S10 of~\cite{SM}).

\section{From Transported Densities to Local Interval States}
\label{sec:local}

\subsection{The two-copy same-center comparison}
\label{sec:same_center}

Fix a deterministic transported field and a microscopic interval $I$. For a bounded Hermitian operator $A$ supported on $I$, let $a_\ell(X)$ denote the expectation of the translate of $A$ centered at $x=\ell X$ at a chosen clock $\tau$, and let $a(X)=\omega_X(A)$ be its value in the proposed local equilibrium $\omega_X$. (For a random entrance, translating two independent copies to a common center does not couple their field realizations, so a separate identification of the fields across copies is required.)

\begin{proposition}[Same-center interval-state lift]
\label{prop:same_center}
Suppose that, for both one and two independent copies of the preparation, every weak spatial limit at the chosen clock obeys the transported marginal constraints and saturates the corresponding entropy bound, with unique maximizing states $\omega_X$ and $\omega_X\otimes\omega_X$, respectively (assuming on the chain that targets have convergent spatially weighted sampled first and second moments; Supplemental Material~\cite{SM}, Sec.~S8). Then for every $f\in C_c^\infty(\R)$ with $f\ge 0$ and every bounded Hermitian $A$ on $I$,
\begin{equation}
\int f(X)\bigl|a_\ell(X) - a(X)\bigr|^2\,\dd\lambda_\ell(X) \longrightarrow 0.
\label{eq:L2_conv}
\end{equation}
\end{proposition}

\emph{Why this holds.}---Form two independent copies $\Gamma_\tau \otimes \Gamma_\tau$ of the evolved state and measure $A\otimes A$ at the \emph{same} spatial center $x$ before integrating over $x$ against $f$. The expectation of this common-center observable is precisely $a_\ell(X)^2$. (Multiplying the two spatial averages instead samples independent centers.) The one-copy and two-copy equilibrium limits therefore yield, for every $f\in C_c^\infty(\R)$,
\begin{equation}
\int f a_\ell\,\dd\lambda_\ell \to \int f a\,\dd X,
\qquad
\int f a_\ell^2\,\dd\lambda_\ell \to \int f a^2\,\dd X.
\label{eq:two_copy_limits}
\end{equation}
For $f\ge 0$, approximate $a$ in $L^2(f\,\dd X)$ by a smooth function $b$. Applying the first limit in~\eqref{eq:two_copy_limits} to the weight $fb$ shows that $\int f|a_\ell - b|^2\,\dd\lambda_\ell \to \int f|a-b|^2\,\dd X$, while the sampled target-moment condition gives $\int f|a-b|^2\,\dd\lambda_\ell \to \int f|a-b|^2\,\dd X$. The triangle inequality and shrinking $\|a-b\|_{L^2(f\,\dd X)}$ establish~\eqref{eq:L2_conv}.

Summing~\eqref{eq:L2_conv} over a finite matrix basis and applying Cauchy--Schwarz yields convergence of the spatial-mean trace distance on $I$. Uniformity over compact time intervals follows by applying the argument along arbitrary converging clock sequences with converging target profiles. On the spin chain, a finite matrix basis already spans all operators on $I$. In the Bose gas, we first restrict to a finite Neumann energy subspace: equality of the local energy traces removes the high-energy diagonal block, and positivity bounds each off-diagonal block by the geometric mean of the two diagonal traces, yielding energy-weighted trace distance convergence (Supplemental Material~\cite{SM}, Sec.~G5).

The physical verification of entropy saturation differs between the two models:
\begin{itemize}
\item In the Bose gas (Secs.~G4--G5 of~\cite{SM}), the relative thermal cost transports separately on rapidity subsets, making the spatial variation bound sharp on both one and two copies at saturation. A regular inverse drive enforces uniqueness of the maximizer; Sec.~G5 of~\cite{SM} also supplies a join-cost criterion for rougher drives.
\item In the XXZ chain (Supplemental Material~\cite{SM}, Secs.~S7--S8), reversibility of the selected Euler trajectory combined with fresh maximizing blocks achieves equality in the integrated entropy bounds. A physical supporting exponent retaining both magnetic ends selects the unique maximizer on one and two copies; Secs.~C7--C8 of~\cite{SM} establish the analogous criteria for charged frames and constrained input families.
\end{itemize}

\subsection{How fine a spatial estimate fixes a preassigned center?}
\label{sec:scale_obstruction}

Spatial-mean convergence~\eqref{eq:L2_conv} does not by itself control a single preassigned microscopic center $x$. To quantify the gap, consider untranslated exponential preparations satisfying either the Bose gas translation bound (Ref.~\cite{WenCompanion2026}, Supplemental Material, Sec.~L5.2) or the spin-chain global second-difference budget (Supplemental Material~\cite{SM}, Sec.~C25; note that a nonconstant profile repeated over an unbounded number of periods need not satisfy this budget). Writing $\varrho_x$ for the evolved interval state on $x+I$ translated back to the origin, unitarity, translation covariance, and restriction yield the Lipschitz modulus
\begin{equation}
\|\varrho_{x+s} - \varrho_x\|_1 \le \frac{C|s|}{\sqrt{\ell}}.
\label{eq:trans_mod}
\end{equation}
Let the target $\sigma_X$ have trace-norm modulus of continuity $\omega$ on a slightly enlarged compact Euler window (uniformly over the clocks considered), and integrate the squared trace error in \emph{microscopic} length:
\begin{equation}
V_\ell = \int_{\mathrm{enlarged}} \|\varrho_y - \sigma_{y/\ell}\|_1^2\,\dd y,
\label{eq:V_ell}
\end{equation}
using counting measure on the chain (with compatible sublattice translates if required). Averaging over a neighboring segment of microscopic length $1\le n = o(\ell)$, the triangle inequality,~\eqref{eq:trans_mod}, and Cauchy--Schwarz give
\begin{equation}
\sup_{x\,\mathrm{interior}}\|\varrho_x - \sigma_{x/\ell}\|_1
\le C'\!\left(\frac{n}{\sqrt{\ell}} + \sqrt{\frac{V_\ell}{n}}\right)
   + \omega\!\left(\frac{2n}{\ell}\right).
\label{eq:point_bound}
\end{equation}
Optimizing $n = \lceil (\ell(1+V_\ell))^{1/3}\rceil$ makes the two explicit terms $O(((1+V_\ell)/\sqrt{\ell})^{1/3})$. Thus the sub-square-root condition $V_\ell = o(\sqrt{\ell})$ suffices to fix every interior preassigned center.

By contrast, the Euler-scale spatial mean $V_\ell = o(\ell)$ from Proposition~\ref{prop:same_center} is strictly insufficient for this inference. Even a scalar profile $(1 - |x|/\sqrt{\ell})_+$ satisfies the $O(|s|/\sqrt{\ell})$ modulus~\eqref{eq:trans_mod} and has vanishing Euler mean ($V_\ell = O(\sqrt{\ell})$), yet retains unit error at $x=0$. This is a sharp scale obstruction for the estimate~\eqref{eq:point_bound}, rather than a dynamical counterexample.

Alternatively, one can control a \emph{signed average} of the state over a centered segment of length $1\ll n\ll \sqrt{\ell}$, whose trace distance from $\varrho_x$ is at most $C' n/\sqrt{\ell}$. For fixed smooth Bose gas preparations, the companion paper Ref.~\cite{WenCompanion2026} (Supplemental Material, Secs.~L5--L10) implements this strategy with $n=\ell^{13/28}$ and a moving entropy bound $\ell^{3/7+o(1)}$, plus local cut costs, and develops additional estimates for energy-weighted norms and the point contact. On the spin chain, Supplemental Material~\cite{SM} Sec.~C11 gives a sufficient centered entropy test and establishes prescribed-center convergence for buffered affine energy profiles; proving the required centered estimate for general curved spin preparations remains open.

\section{Repulsive Bose Gas: Transport without a Common Rapidity Envelope}
\label{sec:gas}

\subsection{Thermodynamic entrance and barrier selection without an envelope}
\label{sec:gas_barrier}

In the repulsive Lieb--Liniger gas~\eqref{eq:Hg}, set $K(k)=\phi'(k)=2c/(c^2+k^2)$, $P_c=K/(2\pi)$, $\mathcal{T}h = P_c*h$, $a_0=1/(2\pi)$, $g = a_0 + \mathcal{T}r$, $\theta=r/g$, $r(b)=\int b(k)r(k)\,\dd k$, and binary entropy density $\mathcal{S}(r)=\int g s_2(\theta)\,\dd k$, with exclusion $0\le r\le g$. Following the Yang--Yang thermodynamic Bethe ansatz~\cite{YangYang1969} [Eqs.~(11), (14), (16)--(17), (25)] and Dorlas~\cite{Dorlas1993} (Theorems~3.1 and~5.1), the pressure $\mathfrak{p}(w)=\sup_r(\mathcal{S}(r)-r(w))$ for a source $w$ satisfies (Supplemental Material~\cite{SM}, Sec.~G2)
\begin{equation}
\begin{aligned}
\varepsilon_w &= w - \mathcal{T}\log(1+\ee^{-\varepsilon_w}),
\qquad
\theta_w = (1+\ee^{\varepsilon_w})^{-1}, \\
I_w(r) &= \mathfrak{p}(w) + r(w) - \mathcal{S}(r)
       = \int g\, D_{\mathrm{Ber}}(\theta\Vert\theta_w)\,\dd k, \\
w[\theta] &= \log\frac{1-\theta}{\theta} - \mathcal{T}\log(1-\theta),
\end{aligned}
\label{eq:G4}
\end{equation}
where $D_{\mathrm{Ber}}$ is binary relative entropy; symmetry of $P_c$ cancels the slot variation $\delta g=\mathcal{T}\delta r$ in the gap formula. Writing $w_\nu(k)=\beta k^2 - \mu$ ($\beta>0$) for the positive-temperature thermal reference $\sigma_R$, $I_\nu=I_{w_\nu}$, and $\theta_\nu=\theta_{w_\nu}$, any sequence of states with $D_R=D(\Gamma_0\Vert\sigma_R)=O(\ell)$ yields via one-time periodic cell measurements an admissible random root law satisfying
\begin{equation}
\liminf_{\ell,R/\ell\to\infty}\frac{D_R}{\ell}
\ge \E\int I_\nu(r_X)\,\dd X + \alpha\,\mu_{\mathrm{lost}}(\R),
\quad 0<\alpha<\beta,
\label{eq:G5}
\end{equation}
where the nonnegative measure $\mu_{\mathrm{lost}}$ records any excess of the physical energy measure over the mean root energy. Because both particle and hole masses are affine in $r$, the Jensen gap of a random root law with barycenter $\bar r$ equals $\E\int g_i D_{\mathrm{Ber}}(\theta_i\Vert\theta_{\bar r})\,\dd k$; hence even mean marked entrance together with $\limsup D_R/\ell \le D_* := \int I_\nu(r_X^0)\,\dd X$ forces deterministic entrance.

Alternatively, one may prescribe canonical local interval convergence on every fixed interval $J$ and bounded local $B$:
\begin{equation}
\int f(X)\Tr\bigl(\Gamma_{\ell,X,0}^J B\bigr)\,\dd X
\longrightarrow \int f(X)\omega_{\theta_0(X)}^J(B)\,\dd X,
\label{eq:G6}
\end{equation}
where $\omega_\theta^J$ is the restriction limit of periodic Bethe states (Ref.~\cite{WenInitial2026}, Supplemental Material, Secs.~I1--I7; Ref.~\cite{WenCompanion2026}, Supplemental Material, Sec.~R2). Crucially, as shown in Sec.~G2 of~\cite{SM}, the concentration of the full separating marked law follows from the \emph{target} $\omega_{\theta_0}^J$ via block smearing, truncation, and unit-count-square domination, without assuming spatial clustering of the prepared matrices $\Gamma_0$.

On the conditional paths of Theorem~\ref{thm:transport}, Eq.~\eqref{eq:Db} reads
\begin{equation}
U = t_0 + \mathcal{T} F(U), \qquad t_0(X,\tau,k) = a_0 X - \frac{k\tau}{\pi},
\label{eq:G7}
\end{equation}
with $F_k = P^0((U^0)^{-1}(\cdot,k),k)$, $F_k(0)=0$, and $0\le F_k'\le 1$. Here the measured primitive $P$ has locally bounded $L^1(\dd k)$ norm on compact windows at almost every time, so $d:=U-t_0=\mathcal{T}P$ is bounded and vanishes as $|k|\to\infty$.

\begin{theorem}[No-envelope selection in the Bose gas]
\label{thm:gas_barrier}
For almost every entrance with $D_*<\infty$, Eq.~\eqref{eq:G7} has a unique solution of the form $U=t_0+d$ with $d\in C_0(\R_k)$, continuous in $(X,\tau)$ and defining a measurable pushforward of the entrance law. Every measured density trace is identified at every clock. For a deterministic entrance:
\begin{enumerate}
\item[(i)] weak marked density traces converge uniformly on compact time intervals, including particle number, momentum, and therefore the particle current;
\item[(ii)] general bounded marked currents, stress, and contact converge as space-time distributions;
\item[(iii)] the spatially tested energy-density error converges to zero in local $L^1$ in time.
\end{enumerate}
No common rapidity envelope over space is required.
\end{theorem}

\emph{Why no rapidity envelope is needed} (Supplemental Material~\cite{SM}, Sec.~G3).---Comparing $\mathfrak{p}$ with a slightly smaller quadratic weight yields from $D_*<\infty$ the linear-growth initial energy bound
\begin{equation}
\int_{|Z|\le L}\!\int (1+k^2) r^0(Z,k)\,\dd k\,\dd Z \le C_0(1+L).
\label{eq:init_energy}
\end{equation}
Fix a compact space-time set and suppose $\|d\|_\infty \le M$. Since $U^0$ has slope at least $a_0=1/(2\pi)$, the inverse initial position $Z$ corresponding to $t_0+d$ satisfies $|Z|\le A_0 + B|k|$ with $A_0 = C + 2\pi M$ and $B = 2\sup|\tau|$. Consequently, $|F_k(t_0+d)| \le \int_{|Z|\le A_0 + B|k|} r^0(Z,k)\,\dd Z$. Summing~\eqref{eq:init_energy} divided by $(2^j L)^2$ over dyadic rapidity shells $2^j L < |k| \le 2^{j+1} L$ bounds the contribution of $|k|>L$ to $\mathcal{T}[F(t_0+d)]$ by $C'[(1+A_0)/L^2 + B/L]$, while on $|k|\le L$ we bound $|F_k(t_0+d)|\le |t_0|+M$ against the truncated Cauchy kernel mass $\frac{2}{\pi}\arctan(L/c)$. Thus
\begin{equation}
\bigl\|\mathcal{T}[F(t_0+d)]\bigr\|_\infty
\le M\!\left[\frac{2}{\pi}\arctan\frac{L}{c} + \frac{C_1}{L^2}\right]
   + C_{L,X,\tau}.
\label{eq:barrier_est}
\end{equation}
Because the missing central kernel mass is asymptotic to $2c/(\pi L)$ while the shell error decays as $O(1/L^2)$, choosing $L$ sufficiently large makes the bracket strictly less than $1$, and then choosing $M$ large traps $[-M,M]$ into itself uniformly on the compact set. Monotone iteration from $-M$ and $+M$ yields lower and upper fixed points in $C_0(\R_k)$. A positive maximum of $|d_1-d_2|\le \mathcal{T}|d_1-d_2|$ is impossible because $P_c>0$ everywhere and $d_1-d_2\in C_0(\R_k)$, proving uniqueness and continuity. Differentiating~\eqref{eq:G7} spatially recovers $U_X=g\ge a_0$ and $\theta=F'_k(U)$ at every clock; at any point of finite density $n_*=r(1)$, the local contraction $\|\mathcal{T}\theta\|_\infty<1$ holds automatically and reproduces the dressed velocity equations
\begin{equation}
\begin{aligned}
2\pi g &= 1^{\mathrm{dr}}, \qquad 2\pi w = (2k)^{\mathrm{dr}}, \qquad j = rv, \\
v(k) &= \frac{(2k)^{\mathrm{dr}}}{1^{\mathrm{dr}}}
     = 2k + \int K(k-q)r(q)[v(q)-v(k)]\,\dd q,
\end{aligned}
\label{eq:G8}
\end{equation}
with $\|v-2k\|_\infty \le 2n_*$, where $b^{\mathrm{dr}}=b+\mathcal{T}(\theta b^{\mathrm{dr}})$.

\emph{Strict extension beyond Ref.~\cite{WenInitial2026}, Theorem~3.}---Modify the thermal bath filling $\theta_\nu$ by setting $\theta_0(X,k)=1$ on the spike $|X|<(1+k^2)^{-3}$ (with any finite-energy value at $X=0$). Its spatial essential supremum is identically $1$ at every rapidity, so no common rapidity envelope $H_0$ with $\|\mathcal{T}H_0\|_\infty<1$ exists. Yet for $0<|X|<1$, the saturated band has width $O(W_X)$ with $W_X=1+|X|^{-1/6}$; the uniform hole fraction outside the band and Cauchy tails yield $1-\|\mathcal{T}\theta_X\|_\infty \gtrsim W_X^{-1}$, hence $g=O(W_X)$ and $I_\nu(r_X^0)=O(W_X^4)$, which is integrable near $X=0$. Thus $D_*<\infty$, smooth inner cutoffs realize this entrance via regular inverse drives~\eqref{eq:G4}, and Theorem~\ref{thm:gas_barrier} uniquely selects the Euler trajectory.

\section{Spin-1/2 XXZ Chain: Real Carriers, Gibbs Entrance, and Common-Sign Transport}
\label{sec:chain}

\subsection{Real carriers, parent recursion, and calibrated rows}
\label{sec:chain_carriers}

On the XXZ chain~\eqref{eq:Hs}, we consider two entrance classes (Supplemental Material~\cite{SM}, Sec.~S1):
\begin{enumerate}
\item \emph{Measured entrance}: for a countable determining family of real carrier densities (including physical spin when required, the fundamental swap at zero, and both interior terminal probes at rational easy-plane angles), $\ell^{-1}\sum_x f(x/\ell)q_x$ converges in mean square to its target integral for every $f\in C_c^\infty(\R)$. Boundedness yields simultaneous concentration of finite polynomials; spatial convergence to translation-ergodic local states suffices.
\item \emph{Finite fundamental Gibbs entrance}: a single unshifted density matrix
\begin{equation}
\begin{aligned}
\Gamma_0 &= \frac{\ee^{-K_0}}{\Tr\ee^{-K_0}}, \\
K_0 &= \sum_x \left[h(X)\bigl(\tfrac{1}{2}-S_x^z\bigr)
     + \sum_{r=0}^{r_0} \beta_r(X) q_{r,x}\right],
\end{aligned}
\label{eq:gibbs_K0}
\end{equation}
constructed from the fundamental local densities $q_{r,x}$ of Sec.~S5 of~\cite{SM} (replacing the field term by $-\mathbf{h}(X)\cdot\mathbf{S}_x$ at isotropy XXX). The smooth bounded real profiles $h,\beta_r$ are chosen independently with arbitrary finite amplitudes (periodic macroscopically or constant outside a compact set, smoothly completed beyond buffers); neither smallness nor commutativity of overlapping terms in $K_0$ is required. This includes thermal release and independent energy-current bias.
\end{enumerate}

Microscopic rows $Y=(X_L,J_L)$ record the expectation and vacuum-zero cut-calibrated right current of the real interval charge
\begin{equation}
\begin{aligned}
Q_{(p,r]} &= \tr_a \frac{-\ii}{2\pi} W_{p,r}^\dagger \partial_u W_{p,r},\\
W_{p,r} &= L_r(u)\cdots L_{p+1}(u),
\end{aligned}
\label{eq:Q_transfer}
\end{equation}
with normalized auxiliary trace $\tr_a$. At fixed interior parameters, open-line bounds control join errors and the difference between the untraced derivative and $Q\otimes\one_a$ uniformly over memory inputs (Supplemental Material~\cite{SM}, Sec.~S2 and supporting chain chapters). A scalar phase $\ee^{\ii\phi}$ shifts $Y$ by $(\phi', -c_\gamma\phi'')/(2\pi)$.

In the easy-plane regime $\Delta=\cos\gamma$ ($0<\gamma<\pi/2$, $c_\gamma=J\sin\gamma/2$), real carriers are indexed by auxiliary dimensions generated from the initial parent pairs $(1,0)$ and $(1,1)$. For a pair $(n,b_n)$, define the signed error $d_n = n\gamma - b_n\pi$ and parity $\nu_n = (-1)^{1-b_n}$. At each unequal step $i$, order the two active parents so that
\begin{equation}
d_A = -e y,\quad d_B=e x,\quad 0<x<y,\quad e=\pm 1.
\label{eq:S3}
\end{equation}
Form $C=A+B$ by adding both entries of the pairs, emitting $A$, replacing $A$ by $C$, and reordering. At a tie ($x=y$), retain the preceding orientation, emit \emph{both} parents, and terminate. For reduced rational $\gamma=l\pi/m$, termination occurs at $x=y=\pi/m$, $C=(m,l)$; for irrational $\gamma/\pi$, the recursion is infinite with $y_i\to 0$. Adjacent pairs form a unimodular basis satisfying $A x + B y = \pi$: any strictly closer residue requires two positive integer coefficients, so $A+B$ is the earliest improvement. This immediately proves the strict Takahashi stability test
\begin{equation}
\begin{aligned}
&\nu_n\sin(j\gamma)\sin((n-j)\gamma)\\
&\qquad=\sin(j\gamma)\sin(j\gamma - d_n)>0
\end{aligned}
\label{eq:takahashi}
\end{equation}
for $1\le j<n$, and characterizes the regular one-sided carrier list (without asserting eigenbasis completeness in degenerate sectors).

Explicitly, the dimension-$n$ gate uses $s=n-1$, $Z|j\rangle=(s/2-j)|j\rangle$, $u'=u+\ii(1-b_n)\pi/2$:
\begin{equation}
\begin{gathered}
L_n(u) = \frac{1}{\sinh(u'+\ii\frac{s+1}{2}\gamma)}\\[-1pt]
{}\times\begin{pmatrix}
\sinh(u'+\ii(\frac{1}{2}+Z)\gamma) & \ii\sin\gamma\,F \\
\ii\sin\gamma\,E & \sinh(u'+\ii(\frac{1}{2}-Z)\gamma)
\end{pmatrix},
\end{gathered}
\label{eq:gate_Ln}
\end{equation}
with $E_{j-1,j}=F_{j,j-1}=[\sin(j\gamma)\sin((s+1-j)\gamma)/\sin^2\gamma]^{1/2}$ (positive imaginary for negative radicands). At a rational tie, keeping $m$ weights with $s=m-1+\delta/\gamma$ ($|\delta|<x$) and the shift of $C$ yields real rows $Y(\delta)$ obeying $\partial_\delta^2 \widehat{Y} = (k/2)^2\widehat{Y}$ in Fourier space $\widehat{f}(k)=\int \ee^{-\ii k u}f(u)\,\dd u$, so two distinct interior labels determine both limiting terminal rows on compact frequency tests.

Define the rapidity convolution operators $D_a(k)=2\cosh(ak/2)$, $S_a=D_a^{-1}$ with kernel $S_a(u)=[2a\cosh(\pi u/a)]^{-1}$, and bare rows $B[y]=(a[y],-c_\gamma a[y]')$ with $a[y](u)=\sin y/[\pi(\cosh(2u)+\cos y)]$. For $0\le b<a$, $D_b S_a$ has a positive kernel of mass $1$. Setting $\mathcal{E}_i = D_x Y_C$, the calibrated available and occupied rows at an ordinary step are (Supplemental Material~\cite{SM}, Sec.~S2)
\begin{equation}
\begin{aligned}
L_i^{(1)} &= Y_A + Y_{C+B}, \qquad
L_i^{(2)} = e B[y] + D_{y-x} Y_B, \\
G_i &= e\bigl(L_i^{(2)} - L_i^{(1)}\bigr), \qquad
R_i = e\bigl(\mathcal{E}_i - L_i^{(1)}\bigr),
\end{aligned}
\label{eq:S4}
\end{equation}
whereas at a rational tie,
\begin{equation}
\begin{aligned}
G_A &= G_B = G_* = B[x] + e(Y_B - Y_A), \\
R_A &= e\bigl(Y(d_A)-Y_A\bigr), \qquad
R_B = -e\bigl(Y(d_B)-Y_B\bigr), \\
\mathcal{E}_* &= Y_A + Y_B + e(R_A - R_B).
\end{aligned}
\label{eq:S5}
\end{equation}
Crucially,~\eqref{eq:S5} represents two independent split experiments sharing a \emph{single} available slot $G_*$, with no complement constraint between the two fillings. Applying Theorem~\ref{thm:transport} twice on $U_*$ closes both terminal rows, and the real label derivative yields the spin row $(1/2-M,-j^z)=(em/2)\int[Y(d_A)-Y(d_B)]\,\dd u$.

\subsection{Exact range of the transport and interval-state theorem}
\label{sec:chain_range}

Combining Theorem~\ref{thm:transport}, the magnetic-boundary closure of Sec.~\ref{sec:graph}, the equilibrium branch calculation for finite sources, and Proposition~\ref{prop:same_center} yields the main spin-chain result (Supplemental Material~\cite{SM}, Secs.~S1--S12).

\begin{theorem}[Spin-chain Euler transport and local states]
\label{thm:chain_main}
On a measured entrance, the closed graph equations select the weak densities of every fixed measured species at every clock, uniformly on compact time intervals, and their absolute currents in space-time; this includes energy (whose physical energy current also admits a fixed-clock spatial trace) and, on the easy axis ($|\Delta|>1$), at isotropy ($|\Delta|=1$), and at every fixed rational easy-plane angle ($\gamma/\pi\in\Q\cap(0,1/2)$), the full spin row with the specified magnetic entrance data.

For the finite fundamental Gibbs entrance~\eqref{eq:gibbs_K0}, on the easy axis and at every fixed rational easy-plane angle, for every compact spatial interval $D$, finite $T_0$, and fixed microscopic interval $I$,
\begin{equation}
\sup_{|\tau|\le T_0}\frac{1}{\ell}\sum_{x/\ell\in D}
\bigl\|\Gamma_\tau^{x,I} - \sigma(x/\ell,\tau)|_I\bigr\|_1 \longrightarrow 0,
\label{eq:S2}
\end{equation}
where $\Gamma_\tau^{x,I}$ is recentered from $x+I$ and $\sigma(X,\tau)$ is the explicitly specified homogeneous equilibrium. At isotropy XXX,~\eqref{eq:S2} holds whenever the entrance zero set of $|\mathbf{h}|$ has measure zero on the buffered base, and separately on an identically zero cone; in a mixed cone, local selection holds above every positive-field mass foot. At each such foot the expected cost of joining two equilibrium blocks is bounded independently of both lengths, even on two copies (Secs.~U6--U8 of~\cite{SM}).
\end{theorem}

Because the trace norm lies \emph{inside} the spatial sum in~\eqref{eq:S2}, convergence yields fixed-time spatial readings of every local current and every fixed norm-quasilocal observable. The same interval assertions hold for any entrance sharing the concentrating readings and the maximal entropy per Euler length on the required buffers (Supplemental Material~\cite{SM}, Sec.~S8). For additional charged readings beyond the neutral sector, Secs.~C1--C8 of~\cite{SM} calibrate currents in fixed cyclic frames at rational angles, while showing that full independent coherence sectors and arbitrarily varying frames require further initial information. Section~S13 and the prescribed-center experiments of Secs.~C1--C13 separate incomplete entrance data from any breakdown of the evolution of a specified smooth Gibbs matrix.

\subsection{Irrational easy-plane Gibbs remainder and common-sign selection}
\label{sec:irrational_gibbs}

Fix an irrational angle $\gamma/\pi\notin\Q$ ($0<\gamma<\pi/2$). The infinite emitted list leaves an unsigned remainder row
\begin{equation}
(d, j_d) = \bigl(\tfrac{1}{2},0\bigr) - \sum_{i} n_i \int R_i(u)\,\dd u,
\qquad d \ge |M|,
\label{eq:rem_def}
\end{equation}
where $n_i$ is the emitted length of step $i$. Joining any stationary component to the polarized vacuum of sign $\sigma=\pm 1$ in both orders at each strict prefix, calibrating against the common cone speed $v_{\mathrm{cone}}$, and passing to the length limit gives (Supplemental Material~\cite{SM}, Sec.~S10)
\begin{equation}
\begin{aligned}
r_\sigma &= d - \sigma M \ge 0, \qquad q_\sigma = j_d - \sigma j^z, \\
|q_\sigma| &\le v_{\mathrm{cone}} r_\sigma, \qquad
\partial_\tau r_\sigma + \partial_X q_\sigma = 0.
\end{aligned}
\label{eq:S39}
\end{equation}
Consequently, for a general measured entrance, a single sign $\sigma$ satisfying $d^0 = \sigma M^0$ almost everywhere on the entire buffered past cone forces $r_\sigma \equiv 0$ and $q_\sigma \equiv 0$ inside the cone, fixing $(M,j^z)=\sigma(d,j_d)$.

We now prove that the finite fundamental Gibbs entrance~\eqref{eq:gibbs_K0} saturates $d^0 = |M^0|$ at every fixed irrational angle, including nonthermal scalar biases and with \emph{no} small-field limit interchange (Supplemental Material~\cite{SM}, Sec.~S10).

\begin{proposition}[Gibbs remainder saturation and common-sign transport]
\label{prop:irrational_gibbs}
At any fixed irrational $\gamma/\pi$, every homogeneous equilibrium slice of~\eqref{eq:gibbs_K0} satisfies $d^0=|M^0|$. Hence, whenever $h(X)$ stays in a single closed half-axis ($\ge 0$ or $\le 0$) throughout a buffered base cone, the evolving state satisfies $(M,j^z)=\sigma(d,j_d)$ with one sign throughout the cone: $\sigma=+1$ for $h\ge0$ and $\sigma=-1$ for $h\le0$ (either if $h\equiv0$ on the base), selecting the weak magnetization at every clock and the absolute spin current in space-time.
\end{proposition}

\emph{Proof outline.}---At each ordinary step $i$, only a bounded number of Taylor vertices meet the impurity in the graded transfer trace, and operator-norm derivatives of the cleared degree-two numerator are bounded by a constant $C$ independently of step $i$ and uniformly over a compact angular neighborhood containing nearby rational terminals. Retaining the possibly large field term $h n_a$ exactly and comparing each block log-trace via $|\log Z(K+D)-\log Z(K)|\le \|D\|$ gives
\begin{equation}
\begin{aligned}
\ee^{-2C} t_i(h) &\le \theta_i^0 \le \ee^{2C} t_i(h), \\
\ee^{-2C}\bigl(1-t_i(h)\bigr) &\le 1-\theta_i^0 \le \ee^{2C}\bigl(1-t_i(h)\bigr),
\end{aligned}
\label{eq:S40}
\end{equation}
where $t_i(h)$ is the pure-field reference filling.

For $h>0$, $t_i(h)\le C_h \ee^{-n_i h}$ uniformly (including rational terminals). Approximate $\gamma$ by rational angles sharing a growing strict prefix \emph{in the frozen equilibrium only}: added lengths strictly increase, so once both remaining parents have length at least $L$, Eq.~\eqref{eq:S40} bounds the omitted occupied length by $2C_h'\sum_{n\ge L} n\ee^{-nh}$. Passing each fixed prefix and the Gibbs magnetization by real-block continuity and equilibrium locality, then sending $L\to\infty$, yields $d^0 = M^0$ (and $d^0 = -M^0$ for $h<0$ by spin reversal).

At $h=0$, $M^0=0$ by spin-flip symmetry. Put $H_i^0 = \int(g_i^0-\rho_i^0)$, $H_0^0=1$, and $d^{(i)}=1/2-\sum_{j<i}n_j\int\rho_j^0$. The zero-frequency hole identities and unimodularity $Ax+By=\pi$ yield
\begin{equation}
2 d^{(i)} = A H_{i-1}^0 + (B-A) H_i^0.
\label{eq:S41}
\end{equation}
Because $\gamma/\pi$ is irrational, the recursion undergoes infinitely many orientation turns, after each of which the smaller-error parent carries the newly created larger dimension, so $B\ge A$ infinitely often. Along this subsequence, $t_i(0)=B^2/(A+B)^2$ is bounded below while $1-t_i(0)\le 2A/B$. Positivity of the transfer inverse gives $H_{i-1}^0 \le 2\int g_i^0$ (passing from stopped rational lists by majorant domination), so~\eqref{eq:S40}--\eqref{eq:S41} give
\begin{equation}
0 \le d^{(i)} \le C A\int g_i^0 \le C' A\int \rho_i^0 \longrightarrow 0
\end{equation}
by summability of the strict occupied lengths. Monotonicity forces $d^0=0$. Because the fixed-step comparison yields no summable infinite-list realization of the outgoing supporting exponent, Proposition~\ref{prop:irrational_gibbs} is a weak reading theorem rather than an interval-state theorem.

\section{Two-period refocusing in both systems}
\label{sec:focus}

Finally, we exhibit a preparation family shared by both the repulsive Bose gas~\eqref{eq:Hg} and the easy-axis XXZ chain~\eqref{eq:Hs} ($\Delta=\cosh\eta$, $\eta>0$) in which the identical deterministic weak charge trajectory coexists with distinct physical currents at prescribed positive clocks (Supplemental Material~\cite{SM}, Secs.~F1--F8).

Fix a clock $T_*>0$, a compact Euler time interval containing $0,T_*/2,T_*$, and a detector $f\in C_c^\infty(\R)$ with $F_f=\int f\,\dd X\neq 0$.

\begin{theorem}[Two-period refocusing in both models]
\label{thm:focus}
For each Hamiltonian ($H_{\mathrm{g}}$ with $0<c<\infty$, and $H_{\mathrm{s}}$ with $\Delta=\cosh\eta$, $\eta>0$), there exists a smooth unit-period focal occupied-density pattern $r^\dagger(y,p)$ with spatial mean $\bar r(p)$ whose statically inverted incoming pattern at dimensionless time $-d$ is prepared twice at physical periods
\begin{equation}
L_A^* = \frac{\ell T_*}{d}, \qquad L_B^* = \frac{\ell T_*}{2d},
\label{eq:F1}
\end{equation}
with $d\to\infty$ slowly enough that $L_{A,B}^*\to\infty$ and $L_{A,B}^*/\ell\to 0$. Both preparations share the same deterministic weak charge trajectory (constant at $\bar r$ on the detector, with positive aligned magnetization on the chain). Yet the limiting difference of readings, $A$ minus $B$, equals $F_f\Delta_l$ at $\tau=T_*$, $-F_f\Delta_l$ at $\tau=T_*/2$, and $0$ at every other fixed clock on the slab, where $\Delta_l$ is the period mean of the focal reading minus the reading at $\bar r$. Here $\Delta_l$ is strictly negative for gas stress, nonzero for the easy-axis longitudinal spin current, and nonzero for the uncut gas energy current using a boosted focal pattern.

More generally, mixing one incoming pattern per model with a fixed probability law $\pi$ of period ratios $\lambda\in[\lambda_-,\lambda_+]\subset(0,\infty)$ at periods $L^*=\ell T_*/(\lambda d)$ gives, for the excess $E_l^{\ell,R}(f,\tau)$ over the coarse GHD prediction at any fixed $\tau>0$,
\begin{equation}
\lim E_l^{\ell,R}(f,\tau) = F_f \Delta_l\,\pi\{T_*/\tau\},
\label{eq:focus_excess}
\end{equation}
both with $R\to\infty$ first then $\ell\to\infty$ and jointly along $\ell,R/\ell\to\infty$.
\end{theorem}

The excess~\eqref{eq:focus_excess} arises from the nonlinearity of the constitutive current: at focal clocks $T_*/\lambda$, the micro-periodic wave reassembles into $r^\dagger$, whose period-averaged current differs from the current of the mean distribution $\bar r$ by $\Delta_l\neq 0$. A scale-dependent period law can detune a focus even when its weak limit possesses an atom; conversely, for $\lambda_+ < 2\lambda_-$, Sec.~F8 of~\cite{SM} reconstructs the atom mass $\pi\{T_*/\tau\}$ from two initial second moments and a pure calibration.

An instructive difference appears in the initial local states of the two models. In the Bose gas, both releases agree initially on every fixed interval in local energy-weighted trace with a \emph{specified} regular generalized equilibrium, uniformly on compact sets of centers (extending Theorem~4 of Ref.~\cite{WenInitial2026} to the unified framework). On the easy-axis spin chain, after uniform random origin averaging, the two releases share a common positive-entropy stationary local limit along a common subsequence with identical preparation entropy per site; identifying that common stationary limit with a prescribed regular nonthermal Gibbs maximizer remains open.

\section{Conclusions and Open Problems}
\label{sec:conclusions}

We have established a common microscopic route from ordered quantum measurements to generalized hydrodynamics in both the repulsive Lieb--Liniger gas and the spin-$1/2$ XXZ chain. Differentiating a single anchored ordered pair before and after smoothing the spatial order closes the conditional current determinant $[G,R]=0$ without higher ordered moments or postulated eigenstate current identities, while path lifting via superposition and area comparison selects the transported occupation graph $P=F(U)$ at every time, including across empty slots. Together with the same-center comparison of two copies, this separates precisely what is determined in space-time, what converges at fixed clocks in spatial mean, and what requires stronger preparation-dependent control at preassigned centers or detectors.

Three sharp open problems emerge directly from our bounds:
\begin{enumerate}
\item \emph{Irrational easy-plane relative current}: when both signs are present, what additional observable fixes the difference of the two fluxes in Eq.~\eqref{eq:S39}?
\item \emph{Preassigned centers on curved spin profiles}: establishing the sub-square-root centered entropy estimate (implying $V_\ell=o(\sqrt{\ell})$ in Sec.~\ref{sec:scale_obstruction}) for general curved finite fundamental Gibbs preparations on the XXZ chain beyond buffered affine energy profiles.
\item \emph{Initial Gibbs identification for easy-axis refocusing}: deciding whether the common positive-entropy stationary initial limit of the two-period easy-axis refocusing family coincides with a prescribed regular nonthermal Gibbs maximizer.
\end{enumerate}

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25865575/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25865575}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}